\documentclass[11pt]{article}
\usepackage[a4paper,hmargin=25mm,vmargin=23mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Sharp equilibrium plateau recovery from early reversible autocorrelations},pdfauthor={Lin Tao}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\R}{\mathcal R}
\newcommand{\ee}{\mathrm e}
\title{Sharp equilibrium plateau recovery from early reversible autocorrelations}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\\small\texttt{lintao\_mailbox@163.com}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
An equilibrium autocorrelation of a reversible finite Markov chain converges exponentially to its stationary projection when a positive spectral gap is known. We determine the precision with which that projection can be inferred from early calibrated scalar records of an unknown bounded observable. An arithmetic menu has an exact Chebyshev minimax radius. Even arbitrary private randomized adaptive timing cannot improve its exact-data exponential count order up to fixed multiplicative factors. A signed correlated Gaussian prior adapted to uniform exponential interpolation ratios gives the private lower. Under bounded absolute noise the usable count is asymptotically limited by the logarithm of inverse noise divided by its iterated logarithm. Lower bounds use a common irreducible generator with a fixed positive gap. Without a common gap the noisy continuum radius is exactly one half. Thus exponential relaxation and stable recognition of equilibrium are distinct.
\end{abstract}

\section{Model and results}
Fix $0<a<b$ and $T>0$. A finite irreducible continuous-time reversible Markov generator $Q$ has invariant probability $\pi$, full nonzero spectrum in $[-b,-a]$, and is self-adjoint in $L^2(\pi)$. The unknown real observable $f$ satisfies $\|f\|_{L^2(\pi)}=1$ and $\|f\|_\infty\le1+\sqrt2$. Its calibrated equilibrium autocorrelation is
\[
 F(s)=\langle f,\ee^{sQ}f\rangle_\pi
 =\int_K\ee^{-s\lambda}\,d\mu(\lambda),\qquad K=\{0\}\cup[a,b],
\]
where $\mu$ is a finite probability. The target is $p=\mu(\{0\})=\langle f,1\rangle_\pi^2=\lim_{s\to\infty}F(s)$. In particular $|F(s)-p|\le\ee^{-as}$. No direct mean or known observable coefficients are given. Unlike a centered ergodic observable, $p$ is not prescribed. Dimension is unrestricted but finite in each world. Both the results and lower examples apply to this physical class, not merely signed formal spectra.

The normalization $F(0)=1$ is free. Each positive-time query in $(0,T]$ has absolute deterministic error at most $\delta$. Consider the specified arithmetic grid of $n$ positive tags, arbitrary deterministic adaptive timing (allowing random output), or arbitrary Borel private randomized adaptive timing with a hard budget of $n$ positive queries, including repeats and early stops. The unknown world is fixed before the private seed; no expected-only budget is used. Policies may be extended measurably to impossible histories. Let $\R_n^{g},\R_n^{d},\R_n^{r}$ be their optimal worst expected absolute errors; $\R_\infty$ is the full early continuum risk. The supremum includes bounded-error records. The lower bounds use either zero error or a single legal midpoint for both worlds, so do not need a seed-aware noise adversary.

Put $\kappa=\operatorname{arcosh}((a+b)/(b-a))=\log((\sqrt b+\sqrt a)/(\sqrt b-\sqrt a))$, $H_\delta=\log(1/\delta)/\log\log(1/\delta)$ for sufficiently small positive $\delta$, and $H_0=\infty$. For $h>0$ set
\[
 A_h=\ee^{-bh},\quad B_h=\ee^{-ah},\quad
 \kappa_h=\operatorname{arcosh}\frac{2-A_h-B_h}{B_h-A_h}.
\]
\begin{theorem}\label{main}
For all $n\ge1$, let $D=1+\cosh(n\kappa)$, $K_*=\sqrt{1+b^2T^2\ee^{2bT}}$, $\sigma=1/(20\sqrt{24})$, and $D_n$ as defined in Section~\ref{adapt}. Then
\begin{align}
 \R_n^g(0)&=\frac{1}{1+\cosh(n\kappa_{T/n})},\\
 \frac1{D_n}&\le \R_n^d(0)\le\R_n^g(0),\\
 \frac{\sigma}{8K_*D}&\le \R_n^r(0)\le\R_n^d(0),\\
 D_n&\le1+\ee^{bT}\cosh(n\kappa).
\end{align}
The private count lower also holds for all $\delta\ge0$. Every private hard-$n$ policy has a fixed physical world with probability of error at least $\sigma/(4K_*D)$ greater than $0.78$. For any joint sequence $\min(n,H_\delta)\to\infty$,
\[
 \frac{-\log\R_n^i(\delta)}{\min(n,H_\delta)}\longrightarrow\kappa
 \quad(i=g,d,r),\qquad
 \lim_{\delta\downarrow0}\frac{-\log\R_\infty(\delta)}{H_\delta}=\kappa .
\]
Without a common positive gap (rates in $(0,b]$), $\R_\infty(\delta)=1/2$ for every $\delta>0$, although exact continuum observations determine $p$.
\end{theorem}

All three exact-count radii are $\Theta_{a,b,T}(\ee^{-n\kappa})$. No exact optimal private multiplicative constant or positive-noise prefactor is claimed. No statement is made about stochastic shot cost, fixed dimension, or nonreversible generators. Classical Laplace inversion has severe instability \cite{bertero}; here the target is the isolated stationary atom and the result quantifies its minimax inference including timing and exact physical lower worlds.

\section{Grid formula and the continuum noise scale}
\begin{lemma}\label{poly}
For probabilities supported on $[A,B]\cup\{c\}$, $c>B$, known moments of degrees $0$ through $m\ge1$ determine the isolated atom with minimax radius $1/(1+C)$, where $z(x)=(2x-A-B)/(B-A)$ and $C=T_m(z(c))$. Here $T_m$ is the Chebyshev polynomial.
\end{lemma}
\begin{proof}
The polynomial $P=T_m(z)/(1+C)$ uniformly approximates the isolated atom indicator to error $1/(1+C)$, both at $c$ and on $[A,B]$. For the lower, take increasing nodes $x_j$ at the $m+1$ affine Chebyshev extrema and let $L_j$ be their polynomial Lagrange fundamentals. $L_j(c)$ has sign $(-1)^{m-j}$, the sign of $T_m(z(x_j))$. Interpolation yields $\sum L_j(c)=1$ and $\sum|L_j(c)|=C$. Consequently
\[
 \eta=\delta_c-\sum_{j=0}^m L_j(c)\delta_{x_j}
\]
annihilates degree $\le m$ and has total variation $1+C$. Its positive and negative parts, divided by $(1+C)/2$, are probabilities with identical moments and atom gap $2/(1+C)$. The triangle inequality forces half that gap even for random output.
\end{proof}
Apply the lemma with $x=\ee^{-h\lambda}$, $c=1$, $[A,B]=[A_h,B_h]$ and $h=T/n$: its moments are precisely the sampled $F(jh)$; pushing the positive pair back into $K$ proves the exact grid formula. Section~\ref{phys} realizes both measures physically.

For $1\le m\le n$ use $h=T\lfloor n/m\rfloor/n\in[T/(2m),T/m]$, or $h=T/m$ for a continuum. The coefficient $\ell^1$ norm of the affine $z$ is at most
\[
 \frac{2+A_h+B_h}{B_h-A_h}\le \frac{4\ee^{bT}}{(b-a)h}.
\]
Submultiplicativity and $T_{j+1}=2zT_j-T_{j-1}$ bound the coefficient norm of $P$ by $(C_0 m)^m$, with $C_0=1+16\ee^{bT}/((b-a)T)$. Reading the actual noisy moment values, and clipping the estimate to $[0,1]$, gives
\begin{equation}\label{up}
 \R_n^g(\delta)\le[1+\cosh(m\kappa_h)]^{-1}+\delta(C_0m)^m.
\end{equation}
The same upper holds for the continuum without $m\le n$. At fixed $a,b,T$, expansion of exponentials gives $\kappa_h=\kappa+O(h)$; thus the bias is $\exp(-\kappa m+O(1))$.

For a uniform noise lower apply Lemma~\ref{poly} with rates $\lambda\in[a,b]$ and external point zero (reverse orientation). The pair matches moments through $N$ and has atom gap $2/(1+\cosh(N\kappa))$. Taylor expansion of $\ee^{-s\lambda}$, with remainder bounded by $(bT)^{N+1}/(N+1)!$, gives
\[
 \sup_{s\in[0,T]}|F_+(s)-F_-(s)|\le2(bT)^{N+1}/(N+1)!.
\]
For fixed $\varepsilon\in(0,1/2)$, choose $N=\lceil(1+\varepsilon)H_\delta\rceil$; the bound is eventually at most $2\delta$ by $\log(k!)\ge k\log k-k$. The same midpoint oracle is legal on every tag for both fixed worlds, so for any query budget or seed the worst expected loss is at least $1/(1+\cosh(N\kappa))$. Conversely in \eqref{up} choose $m=\min(n,\lfloor(1-\varepsilon)H_\delta\rfloor)$ (drop $n$ for continuum). With $L=\log(1/\delta)$ the noise term is eventually at most $\exp(-\varepsilon L/2)$, negligible relative to the bias. Letting $\varepsilon\downarrow0$ proves the continuum limit and the achievable joint exponent.

\section{Deterministic adaptive timing}\label{adapt}
Take the increasing Chebyshev-extremal rate nodes $\lambda_0,\ldots,\lambda_n\in[a,b]$ and let $L_j(0)$ denote the corresponding exterior polynomial Lagrange weights. By the sign/interpolation argument of Lemma~\ref{poly}, $\sum L_j(0)=1$, $\sum|L_j(0)|=\cosh(n\kappa)$. Define
\[
 A_j=\ee^{\lambda_jT}|L_j(0)|,\quad
 D_n=1+\sum_jA_j,\qquad
 \bar\mu=(1,A_0,\ldots,A_n)/D_n.
\]
In particular $1+\cosh(n\kappa)\le D_n\le1+\ee^{bT}\cosh(n\kappa)$.
\begin{lemma}\label{hciz}
For any $n$ distinct positive times $t_i\le T$, with $t_0=0$, there are unique real weights $W_j$ with $\sum_jW_j\ee^{-t_i\lambda_j}=1$ at every time. They satisfy $\sum W_j=1$ and
\[
 1\le R_j:=W_j/L_j(0)\le\ee^{\lambda_jT},\qquad |\log R_j-\log R_k|\le T|\lambda_j-\lambda_k|.
\]
\end{lemma}
\begin{proof}
For real diagonal $A=\operatorname{diag}(t_i)$ and $B=\operatorname{diag}(-\lambda_j)$ of size $m=n+1$, the normalized Haar HCIZ formula \cite{iz,mc} reads
\[
 I(A,B)=\int_{U(m)}\ee^{\operatorname{Tr}(AUBU^*)}\,dU
 =\frac{\prod_{k=1}^{m-1}k!\det[\ee^{t_i B_j}]}{\Delta(t)\Delta(B)},
\]
where $\Delta(x)=\prod_{i<j}(x_j-x_i)$ is signed in the displayed order. The integral is positive, so the exponential matrix is invertible. Cramer's rule replaces its $j$th column by ones, replacing $B_j=-\lambda_j$ by zero without reordering. Its Vandermonde ratio is exactly $\prod_{k\ne j}(0-B_k)/(B_j-B_k)=L_j(0)$. The new integrand is the old one times $\ee^{\lambda_j(U^*AU)_{jj}}\in[1,\ee^{\lambda_jT}]$. Dividing positive integrals proves the amplitude bound, uniform even in arbitrarily clustered distinct tags. For the pairwise bound, compare the two positive numerator integrals: permute the replaced diagonal spectra to align the inserted zero and all common entries. Only one diagonal coordinate then differs, by $\lambda_j-\lambda_k$. Haar invariance permits this permutation, and $0\le A\le TI$ bounds the integrand ratio between $\ee^{-T|\lambda_j-\lambda_k|}$ and $\ee^{T|\lambda_j-\lambda_k|}$. The denominator is common, proving the log bound. The zero row supplies the sum.
\end{proof}

Run any deterministic adaptive policy hypothetically on the single reference $\bar\mu$, fixed independently of its choices. Pad the distinct positive times actually queried up to $n$ with arbitrary distinct extra positive times, only as algebraic constraints, not as queries. Lemma~\ref{hciz} gives the signed null measure $\nu=\delta_0-\sum_jW_j\delta_{\lambda_j}$. The probabilities $\mu_\pm=\bar\mu\pm\nu/D_n$ are nonnegative by $|W_j|\le A_j$, have total mass one, and yield identical reference data on the actual tags. Induction gives exactly the same entire path and stop for both worlds; their stationary masses differ by $2/D_n$. They are selected before either real run, so the triangle inequality proves the deterministic lower. Repeated tags, zero and early stopping introduce no difficulty. This proof cannot simply choose the pair after observing a private random seed.

\section{Private adaptive timing: correlated innovations}
Label the stationary node $x_0=0$ and the band nodes $x_{j+1}=\lambda_j$, with $M=n+2$. Instead of the deterministic reference, choose $\tilde\mu=(1,|L_0(0)|,\ldots,|L_n(0)|)/D$, signs $s_0=1$, $s_{j+1}=-\operatorname{sign}L_j(0)$. Define an invertible lower triangular map on innovations by
\[
 (\mathcal L z)_0=z_0,\qquad
 (\mathcal L z)_i=z_0+\sum_{j=1}^i\sqrt{(x_j-x_{j-1})/b}\,z_j.
\]
The gaps are positive and their scaled sum is at most one. Here $\odot$ denotes componentwise multiplication. Set $g=\mathcal L^T(\tilde\mu\odot s)\ne0$, and for $G\sim N(0,I_M)$ let $Z=P_{g^\perp}G$, $X=\mathcal L Z$, and
\[
 \mu_i(Z)=\tilde\mu_i(1+\sigma s_i X_i).
\]
Total mass is exactly one because $g\cdot Z=0$. Initially this Gaussian law is auxiliary: it can contain negative masses. Its legal truncation will be fixed before the seed, with a dimension-independent probability bound.

Write $Y_i=(\mathcal L G)_i-G_0$. This is a finite square-integrable martingale with $Y_0=0$ and $\mathbb E Y_{M-1}^2\le1$. For $Y^*=\max_i|Y_i|$, stopping at its first crossing of a positive threshold $t$ and conditional Jensen give $t\Pr(Y^*\ge t)\le\mathbb E(|Y_{M-1}|1_{\{Y^*\ge t\}})$. Integrating the inequality in $t$ and using Cauchy--Schwarz yields $\mathbb E(Y^*)^2\le4\mathbb E Y_{M-1}^2\le4$. Therefore $\mathbb E\max_i|(\mathcal L G)_i|^2\le10$. The projection correction is
\[
 \mathcal L(G-Z)=\mathcal L(g/\|g\|)\langle g/\|g\|,G\rangle .
\]
Each row of $\mathcal L$ has squared norm at most two, so the expected squared supremum of the correction is at most two. Hence $\mathbb E\max_i|X_i|^2\le2(10+2)=24$, without assuming independence of the correction. With the constant $\sigma$ in Theorem~\ref{main}, Markov's inequality gives
\[
 E=\{\max_i|\sigma X_i|\le1/2\},\qquad \Pr(E^c)\le4\sigma^2\cdot24=0.01.
\]
Condition on $E$ before the independent private seed. All masses lie between $\tilde\mu_i/2$ and $3\tilde\mu_i/2$, hence the legal prior is fixed independently of tags and policy. The unconditioned Gaussian is used only for the following variance argument.

For a fixed seed the exact report at $t$ is $F_{\tilde\mu}(t)+\sigma b_t\cdot Z$, with $b_t=\mathcal L^T(\tilde\mu\odot s\odot(\ee^{-tx_i})_i)$. Pad after stopping with uninformative zero times. Given the realized history, the next row is fixed and Borel. Initially $Z$ is isotropic Gaussian in $g^\perp$. If its conditional covariance is the projection $P$ onto the current nullspace, split its centered Gaussian into an independent normal component along $Pb_t$ and the orthogonal remainder. When $Pb_t\ne0$, exact observation determines that scalar and leaves covariance
\[
 P-\frac{(Pb_t)(Pb_t)^T}{\|Pb_t\|^2}.
\]
If $Pb_t=0$, the report is determined and adds no constraint. Sequential measurable kernels on rank strata give by induction a Gaussian conditional law on the affine observation plane for almost every history. This does not assume the final adaptive matrix independent of the unknown. Stopping and zero padding add no hidden information.

The conditional target $p=\tilde\mu_0(1+\sigma Z_0)$ has standard deviation $\sigma\|Pe_0\|/D$. Pad distinct positive queried times algebraically as before. Apply Lemma~\ref{hciz} and write $r_0=1$, $r_{j+1}=W_j/L_j(0)$. By the one-coordinate and pairwise comparisons, $|\log r_i-\log r_j|\le T|x_i-x_j|$ holds also for node zero, and $1\le r_i\le\ee^{bT}$. Hence $|r_i-r_j|\le T\ee^{bT}|x_i-x_j|$. Put $v=\mathcal L^{-1}r$. Its first coordinate is one, and its squared norm satisfies
\[
 \|v\|^2=1+\sum_{i=1}^{M-1}
 \frac{b(r_i-r_{i-1})^2}{x_i-x_{i-1}}
 \le1+b^2 T^2\ee^{2bT}=K_*^2 .
\]
By the signs fixed in the prior, $g\cdot v=(1-\sum W_j)/D=0$ and $b_t\cdot v=(1-\sum W_j\ee^{-t\lambda_j})/D=0$ at every actual query, even after dependent rows and stops. Thus $Pv=v$, and $\|Pe_0\|\ge |v_0|/\|v\|\ge 1/K_*$. The conditional standard deviation is at least $s_*=\sigma/(K_*D)$ uniformly. A history-dependent null direction certifies variance within one fixed prior, not a world chosen after the seed.

Given seed and transcript, any estimator is a fixed number. Interval length and the maximum Gaussian density bound its conditional probability of absolute error below $s_*/4$ by $1/(2\sqrt{2\pi})<0.20$. Integrate over the auxiliary histories and seeds, then condition on $E$: the failure probability is greater than $0.79$ since $\Pr(E^c)\le0.01$. The truncation depends only on the world. Some fixed legal world has seed failure probability greater than $0.78$, and the legal expected loss averaged over worlds exceeds $s_*/8$. This proves the private count lower with a constant independent of $n$. The transfer used only a bounded failure indicator on the auxiliary law.

By choosing zero measurement error, $-\log\R_n^r(\delta)\le n\kappa+O(1)$. For $n\le H_\delta$ this establishes the required limsup; for $n>H_\delta$ the common midpoint continuum lower establishes it with $(1+\varepsilon)\kappa$. The grid upper already gives the reverse limits, including exact data. This completes Theorem~\ref{main}.

\section{Genuine physical models and interpretation}\label{phys}
For any two lower measures with common union of positive rates $\lambda_j$, let $p_\pm$ be the stationary masses and $w_j^\pm$ their band masses. Take a pair of states for every positive-rate union node, with total stationary mass $q_j=(w_j^++w_j^-)/2>0$, split equally; add a dummy pair if needed to make total mass one, with an arbitrary band rate and zero weights. If both band masses vanish use only a dummy pair. Let $Q_0$ flip each pair at rate $(\lambda_j-a)/2$ and let $U$ project onto global constants (matrix rows equal $\pi$). Then $Q=Q_0+a(U-I)$ is conservative, reversible and irreducible, since reset supplies strictly positive off-diagonal rates. The global constant has eigenvalue zero; centered pair constants have eigenvalue $-a$ and pair differences $-\lambda_j$. This proves the full spectral constraint, not only a gap on observed modes. On pair $j$ choose $f$ with values $\sqrt p\pm\sqrt{w_j/q_j}$ and on the dummy $\sqrt p$. The norm squared is $p+\sum w_j=1$, the mean is $\sqrt p$, the exact correlation has the specified spectral law, and $w_j/q_j\le2$ gives the required uniform observable bound. Thus the grid and continuum lower pairs share a genuine generator and stationary distribution.

For the deterministic construction instead choose the fixed $q_j=A_j/(D_n-1)$ for all its worlds. Their band masses satisfy $w_j\le 2\bar\mu_{j+1}\le2q_j$. For the legal correlated Gaussian prior choose $q_j=|L_j(0)|/\cosh(n\kappa)$, so $w_j\le(3/2)\tilde\mu_{j+1}\le (3/2)q_j$. Each construction separately uses the same generator on $2(n+1)$ states for all its worlds, independent of query history and seed. This also permits the generator and stationary law to be announced to the learner; the observable remains unknown. The spectral-probability upper applies to every allowed chain by self-adjointness.

Without the common gap, choose $0<\lambda\le b$ with $\lambda T\le2\delta$. On one symmetric two-state chain of flip rate $\lambda/2$ compare the constant observable $1$ with the sign observable $(1,-1)$. Their spectra are $\delta_0$ and $\delta_\lambda$, their target gap one and their early discrepancy at most $\lambda T$. The common midpoint proves radius $1/2$, attained by the constant estimate. Exact continuum equality instead gives identical analytic transforms and all compact moments, hence identical measures by polynomial density.

The positive gap therefore guarantees both uniform forward exponential convergence and noisy uniform inferability, but the latter has only subpower precision in early observation noise. An independent mean measurement would remove the entire difficulty; it is an extra observation lock, not an estimator using the given data. These statements concern a fixed gap, cap and early window and are not uniform as the gap closes. They concern target-specific recovery, not recovery of the entire generator or a universal dynamical law.

\paragraph{Reproducibility and disclosure.}
The accompanying exact arithmetic diagnostics check the finite moment and exponential interpolation identities, positivity, physical generator and signed pairwise exponential weights, correlated innovation and posterior null-direction calculations. They supplement, rather than replace, the analytic arguments. This work was developed under the author's direction with extensive assistance from OpenAI ChatGPT in mathematical research, checking, and manuscript preparation.

\end{document}